\documentclass[11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\usepackage{enumitem}
\usepackage{microtype}

\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\R}{\mathbb R}

\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.5\linespacing\@plus.7\linespacing}{.5\linespacing}%
  {\normalfont\bfseries}}
\makeatother

\begin{document}

\title[Sharp Critical Threshold and Degenerate Bifurcation]{Sharp Critical Threshold, Global Positive Branch, and Degenerate Secondary Bifurcation for a Cooperative Cubic Integral Equation}

\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}


\begin{abstract}
We study the nonlinear integral equation \(A(p)-\lambda\mathcal Kp=g\), where \(A(s)=s+\eta s^3\), \(\eta>0\), and \(\mathcal K\) is generated by a continuous nonnegative kernel on a compact metric space with a finite nonzero positive Borel measure. First, for \emph{every} continuous nonnegative kernel, we prove that the reciprocal spectral radius \(1/r(\mathcal K)\) is the sharp uniform uniqueness threshold over all forcings, including the critical endpoint \(\lambda r(\mathcal K)=1\) (with the convention that uniqueness holds for every \(\lambda\ge0\) if \(r(\mathcal K)=0\)); when \(r(\mathcal K)>0\), above the threshold the zero-forcing equation has at least three solutions. The endpoint is obtained from a compression lemma for positive integral operators that avoids any irreducibility or pointwise positivity assumption; this lemma is a special case of general supersolution criteria due to Delmas, Dronnier and Zitt and to Delmas, Lefki and Zitt. Second, under strong positivity, we describe the unique global positive branch: it is real-analytic and strictly increasing in \(\lambda\), its linearization is invertible with a positive inverse for every supercritical coupling, and its sharp threshold and large-coupling asymptotics are governed by explicit spectral and nonlinear profile equations. Third, at every algebraically simple positive secondary eigenvalue we derive an explicit two-term Lyapunov--Schmidt expansion; when the cubic coefficient vanishes and the quartic coefficient is nonzero, a computable fourth-order coefficient determines whether the degenerate branch is supercritical or subcritical.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

This paper concerns the cooperative Hammerstein equation
\begin{equation}\label{eq:main}
A(p(x))-g(x)-\lambda\int_K W(x,y)p(y)\,\dd\mu(y)=0,
\qquad x\in K,
\end{equation}
where \((K,\mu)\) is a compact metric space with a finite nonzero positive Borel measure, \(W\ge0\) is continuous, \(\lambda\ge0\), and
\begin{equation}\label{eq:A}
A(s):=s+\eta s^3,\qquad \eta>0.
\end{equation}
The map \(A:\R\to\R\) is a strictly increasing \(C^\infty\) diffeomorphism with \(A'(s)=1+3\eta s^2\ge1\), and its inverse \(B:=A^{-1}\) is odd, smooth, and satisfies \(0<B'(y)\le1\).

For a cooperative integral operator
\[
(\mathcal Kp)(x):=\int_K W(x,y)p(y)\,\dd\mu(y),
\]
the classical contraction argument gives uniqueness whenever \(\lambda\|\mathcal K\|<1\). Standard positive-operator and Hammerstein results give uniqueness for \(\lambda r(\mathcal K)<1\), where \(r(\mathcal K)\) is the spectral radius \cite{Hammerstein,Amann1970,Amann1976,Krasnoselskii,Zabreiko,Thieme,Webb}. The critical endpoint \(\lambda r(\mathcal K)=1\) is usually excluded because the linear resolvent \(I-\lambda\mathcal K\) is not invertible there.

Our first result removes this restriction without requiring strong positivity or irreducibility. For every continuous nonnegative kernel and every \(\eta>0\),
\[
\lambda r(\mathcal K)\le1
\quad\Longrightarrow\quad
\text{the solution of \eqref{eq:main} is unique for every }g\in C(K),
\]
with the additional convention that if \(r(\mathcal K)=0\), uniqueness holds for every \(\lambda\ge0\). No irreducibility, strong positivity, or pointwise positivity of the kernel is required at the endpoint. The endpoint step uses the compression lemma in Section~\ref{sec:threshold}: if \(Q\ge1\) and \(Q>1\) whenever \(h\ne0\), then \(M_{1/Q}\mathcal K\) cannot have eigenvalue \(r(\mathcal K)\) with eigenfunction \(h\). This lemma is a special case of the general supersolution criteria of Delmas--Dronnier--Zitt \cite{DelmasDronnierZitt} and Delmas--Lefki--Zitt \cite{DelmasLefkiZitt}, which proceed by restricting the kernel to the support of the test function and pairing with a nonnegative left eigenfunctional of the restricted operator; Lemma~5.2 of \cite{DelmasDronnierZitt} and Lemma~2.6(ii) of \cite{DelmasLefkiZitt}, applied with \(v=|h|\) and \(\lambda=r(\mathcal K)\), yield it directly. Away from the endpoint the proof is the usual comparison \(r(M_{1/Q}\mathcal K)\le r(\mathcal K)\). The theorem also shows that for \(\lambda r(\mathcal K)>1\) the zero-forcing equation has at least the three solutions \(0,\pm p_\lambda\); this multiplicity phenomenon fits into the broader ordered and variational theory of Hammerstein equations \cite{Amann,Ghanmi,LiLiLiang}.

It is useful to separate the classical and known ingredients from the contributions of this paper. Away from the endpoint, the comparison \(r(M_{1/Q}\mathcal K)\le r(\mathcal K)\) and the Krein--Rutman simplicity of the principal eigenvalue are standard. The compression lemma in Section~\ref{sec:threshold} is also known: it is a special case of the supersolution criteria of \cite{DelmasDronnierZitt,DelmasLefkiZitt} recalled above. Its role in our proof is to force a strict spectral drop at the endpoint even for reducible kernels, replacing irreducibility or pointwise positivity by a restriction to the support of \(h\) and a left Krein--Rutman test on \(L^2\); our contribution in Section~\ref{sec:threshold} is the application of this criterion to endpoint uniqueness for arbitrary continuous nonnegative kernels. In Sections~\ref{sec:positive} and~\ref{sec:secondary}, monotone iteration, Krein--Rutman theory, and Lyapunov--Schmidt reduction are combined with the new quantitative identities \(S_\lambda p_\lambda=\frac{1+\eta p_\lambda^2}{1+3\eta p_\lambda^2}p_\lambda\) and \(\mathcal K w=w^3\), as well as the fourth-order coefficient formula for degenerate secondary branches. The Lyapunov--Schmidt reduction itself is standard; the contribution of Section~\ref{sec:secondary} is the explicit computable coefficient and the resulting degenerate criterion.

The second part of the paper is devoted to the positive branch and to secondary bifurcations under the operator-theoretic strong-positivity condition
\begin{equation}\label{eq:strong}
f\in C(K),\quad f\ge0,\quad f\not\equiv0
\quad\Longrightarrow\quad
(\mathcal Kf)(x)>0\quad\text{for every }x\in K.
\end{equation}
This condition is satisfied, for instance, by \(W(x,y)=|x-y|^\alpha\) on an interval with Lebesgue measure, although the kernel vanishes on the diagonal. Under \eqref{eq:strong}, the principal eigenvalue \(r\) is algebraically simple with a strictly positive eigenfunction. We prove that the unique positive solution \(p_\lambda\) existing for every \(\lambda>1/r\) depends real-analytically and strictly monotonically on \(\lambda\), that its linearization
\[
L_\lambda:=A'(p_\lambda)I-\lambda\mathcal K
\]
is invertible for every \(\lambda>1/r\) with a strictly positive inverse, and that the derivative \(p_\lambda'=L_\lambda^{-1}\mathcal Kp_\lambda\) is strictly positive. Thus the positive branch has no fold, no secondary bifurcation, and no loss of hyperbolicity. We also obtain its sharp behavior near the threshold and as \(\lambda\to+\infty\); the latter is governed by the nonlinear profile equation \(\mathcal K w=w^3\), not by the linear principal eigenfunction in general.

Finally, at every algebraically simple positive secondary eigenvalue \(\sigma\ne r\) of \(\mathcal K\), using standard Lyapunov--Schmidt reduction \cite{Zeidler,Deimling,CrandallRabinowitz}, we derive a two-term expansion
\[
\lambda(s)=\frac1\sigma+c\,s^2+d\,s^4+O(s^6)
\]
along the sign-changing branch emanating from \((0,1/\sigma)\). The cubic coefficient is \(c=\eta\psi(\varphi^3)/\sigma\). When \(c=0\), we give an explicit formula for the quartic coefficient \(d\) involving the inverse of \(I-\sigma^{-1}\mathcal K\) restricted to \(\ker\psi\). When \(c=0\) and \(d\ne0\), this gives a computable criterion for the degenerate pitchfork to be supercritical or subcritical. In the symmetric case \(c>0\) and the degeneracy cannot occur.

The paper is organized as follows. Section~\ref{sec:setting} fixes the functional setting and existence. Section~\ref{sec:threshold} contains the compression lemma and the universal sharp critical-threshold theorem. Section~\ref{sec:positive} treats strongly positive kernels, the principal pitchfork, the global positive branch, its critical and large-coupling asymptotics. Section~\ref{sec:secondary} contains the secondary Lyapunov--Schmidt expansion and the fourth-order degenerate criterion. Section~\ref{sec:conclusion} contains concluding remarks.

\section{Functional setting and well-posedness}\label{sec:setting}

We fix the functional setting and record the basic existence and spectral-radius facts used throughout.

Let \(K\) be a compact metric space and let \(\mu\) be a finite nonzero positive Borel measure on \(K\). We write \(C(K)\) for the real Banach space of continuous functions with the supremum norm \(\|\cdot\|_\infty\), and \(1_K\) for the constant function \(1\). Let
\[
W\in C(K\times K),\qquad W(x,y)\ge0,
\]
and define the positive integral operator
\begin{equation}\label{eq:K}
(\mathcal Kp)(x):=\int_K W(x,y)p(y)\,\dd\mu(y).
\end{equation}
Because \(W\) is continuous and \(K\) is compact, \(\mathcal K\) is compact on \(C(K)\) by Arzel\`a--Ascoli, with norm
\[
\|\mathcal K\|_{\mathcal L(C(K))}
=\sup_{x\in K}\int_K W(x,y)\,\dd\mu(y).
\]
We denote by \(r(\mathcal K)\) the spectral radius of \(\mathcal K\) acting on \(C(K)\). The same kernel defines a Hilbert--Schmidt, hence compact, positive operator on \(L^2(K,\mu)\).

For \(\eta>0\), put \(B:=A^{-1}\). A solution of \eqref{eq:main} in \(C(K)\) is a fixed point of
\[
T_{\lambda,g}(p):=B(g+\lambda\mathcal Kp).
\]

\begin{proposition}[Existence for every coupling]\label{prop:existence}
Let \(W\in C(K\times K)\), \(W\ge0\), \(\eta>0\), \(g\in C(K)\), and \(\lambda\ge0\). Then \eqref{eq:main} has at least one solution \(p\in C(K)\).
\end{proposition}

\begin{proof}
Since \(B(y)/y\to0\) as \(|y|\to\infty\), choose \(\varepsilon>0\) with \(\varepsilon\lambda\|\mathcal K\|<1\) and \(R>0\) such that \(|B(y)|\le\varepsilon|y|\) for \(|y|\ge R\). Let \(C:=\sup_{|y|\le R}|B(y)|<\infty\) and choose \(M>0\) such that
\[
M\ge C,\qquad (1-\varepsilon\lambda\|\mathcal K\|)M\ge\varepsilon\|g\|_\infty.
\]
Then, for \(|y|\le\|g\|_\infty+\lambda\|\mathcal K\|M\), one has \(|B(y)|\le M\): if \(|y|\le R\) this follows from \(C\le M\), while if \(|y|>R\) then
\[
|B(y)|\le\varepsilon|y|\le\varepsilon\bigl(\|g\|_\infty+\lambda\|\mathcal K\|M\bigr)\le M.
\]
The closed ball \(\{p\in C(K):\|p\|_\infty\le M\}\) is convex and invariant under \(T_{\lambda,g}\). Moreover \(T_{\lambda,g}\) is continuous and maps bounded sets into relatively compact sets because \(\mathcal K\) is compact and \(B\) is continuous. Schauder's fixed-point theorem yields a fixed point.
\end{proof}

\begin{lemma}[Comparison of spectral radii]\label{lem:spectral-radius}
Let \(\mathcal K\) be as above. If \(r(\mathcal K)>0\), then the spectral radii of \(\mathcal K\) on \(C(K)\) and on \(L^2(K,\mu)\) coincide.
\end{lemma}

\begin{proof}
Let \(\mathcal K_2\) be the operator induced by the same kernel on \(L^2(K,\mu)\). If \(\mathcal K_2f=\alpha f\) for some \(f\in L^2(K,\mu)\) and \(\alpha\ne0\), then \(f\in L^1(K,\mu)\) because \(\mu(K)<\infty\). Since \(W\) is bounded, the function
\[
g(x):=\alpha^{-1}\int_K W(x,y)f(y)\,\dd\mu(y)
\]
is continuous on \(K\), and \(g=f\) \(\mu\)-a.e. Therefore, for every \(x\in K\),
\[
(\mathcal K g)(x)=\int_K W(x,y)g(y)\,\dd\mu(y)
=\int_K W(x,y)f(y)\,\dd\mu(y)
=\alpha g(x),
\]
so \(g\) is an eigenfunction of \(\mathcal K\) on \(C(K)\). Conversely, every eigenfunction in \(C(K)\) belongs to \(L^2(K,\mu)\). Thus the nonzero spectra of \(\mathcal K\) and \(\mathcal K_2\) coincide. Since both operators are compact and \(r(\mathcal K)>0\), their spectral radii are their largest nonzero eigenvalue moduli, and the assertion follows.
\end{proof}

For later use, note the standard bound
\begin{equation}\label{eq:apriori}
\|p\|_\infty+\eta\|p\|_\infty^3
=\|A(p)\|_\infty
\le\lambda\|\mathcal K\|\,\|p\|_\infty,
\end{equation}
valid for every nonzero solution with \(g=0\). Hence every nonzero solution satisfies
\begin{equation}\label{eq:apriori2}
1+\eta\|p\|_\infty^2\le\lambda\|\mathcal K\|.
\end{equation}

\section{Sharp critical threshold}\label{sec:threshold}

The main point of this section is that neither strong positivity nor irreducibility is needed for uniqueness at the critical coupling.

\begin{lemma}[Compression lemma]\label{lem:compression}
Let \(r:=r(\mathcal K)>0\). Suppose \(Q\in C(K)\), \(Q\ge1\), and \(0\ne h\in C(K)\) satisfy
\begin{equation}\label{eq:compression-eq}
M_{1/Q}\mathcal K h=r h.
\end{equation}
Then \(Q\) cannot satisfy \(Q(x)>1\) for every \(x\in\{h\ne0\}\).
\end{lemma}

\begin{proof}
Suppose \(Q(x)>1\) whenever \(h(x)\ne0\), and put \(U:=\{h\ne0\}\). Then \(U\) is nonempty and open. We claim \(\mu(U)>0\). Indeed, if \(\mu(U)=0\), then \(h=0\) \(\mu\)-a.e., so \(\mathcal K h=0\), and \eqref{eq:compression-eq} forces \(h=0\), a contradiction.

Consider the positive integral operator \(\mathcal K_U\) on \(L^2(U,\mu|_U)\) with kernel \(W|_{U\times U}\). Since \(W\) is bounded and \(\mu(U)<\infty\), \(\mathcal K_U\) is Hilbert--Schmidt and hence compact. Extend every \(f\in L^2(U)\) by zero to \(K\). For \(n\ge1\) and \(x\in U\),
\[
|\mathcal K_U^n f(x)|\le \mathcal K_U^n|f|(x)\le \bigl(\mathcal K^n|f|\bigr)(x),
\]
because the intermediate integrations defining \(\mathcal K_U^n\) are restricted to \(U^{n-1}\), while those defining \(\mathcal K^n\) are over \(K^{n-1}\). Consequently
\[
\|\mathcal K_U^n\|_{L^2(U)\to L^2(U)}
\le \|\mathcal K^n\|_{L^2(K)\to L^2(K)},
\]
and therefore \(r(\mathcal K_U)\le r_{L^2}(\mathcal K)\). By Lemma~\ref{lem:spectral-radius}, \(r_{L^2}(\mathcal K)=r\).

Because \(h=0\) outside \(U\), we have \(\mathcal K_Uh=\mathcal K h\) on \(U\). By \eqref{eq:compression-eq}, \(\mathcal K_Uh=rQh\) on \(U\). Set \(u:=|h|\). Positivity of \(\mathcal K_U\) gives
\[
\mathcal K_Uu\ge |\mathcal K_Uh|=rQu>ru\qquad\text{on }U,
\]
since \(Q>1\) on \(U\). Iterating yields \(\mathcal K_U^nu\ge r^nu\). Since \(\mu(U)>0\) and \(u>0\) pointwise on \(U\), \(u\) is nonzero in \(L^2(U)\); taking \(L^2\)-norms gives
\[
\|\mathcal K_U^nu\|_{L^2(U)}\ge r^n\|u\|_{L^2(U)},
\]
and hence \(r(\mathcal K_U)\ge r\). Thus \(r(\mathcal K_U)=r\).

The adjoint operator \(\mathcal K_U^*\) is again compact and positive on the Banach lattice \(L^2(U,\mu|_U)\). Since \(L^2(U,\mu|_U)\) has order-continuous norm and its positive cone is total and normal, the Banach-lattice version of the Krein--Rutman theorem applies to the compact positive operator \(\mathcal K_U^*\) \cite{KreinRutman,Schaefer,LemmensNussbaum}. Because \(r(\mathcal K_U^*)=r>0\), it yields a nonzero nonnegative \(\zeta\in L^2(U)\) with \(\mathcal K_U^*\zeta=r\zeta\). Then
\[
r\int_U\zeta u
=\int_U\zeta\,\mathcal K_Uu
\ge r\int_U\zeta Qu
=r\int_U\zeta u+r\int_U\zeta(Q-1)u.
\]
Since \(\zeta\ge0\) is nonzero and \((Q-1)u>0\) everywhere on \(U\) (and \(\mu(U)>0\)), the product \(\zeta(Q-1)u\) is positive on a set of positive measure, so the last integral is positive, a contradiction. This proves the lemma.
\end{proof}

\noindent\emph{Relation to the literature.} Lemma~\ref{lem:compression} is a special case of the general supersolution criteria of Delmas--Dronnier--Zitt \cite{DelmasDronnierZitt} and Delmas--Lefki--Zitt \cite{DelmasLefkiZitt}. Set \(A:=\{h\ne0\}\) and \(v:=|h|\); as shown in the proof, \(\mu(A)>0\). From \(M_{1/Q}\mathcal K h=rh\) we obtain \(\mathcal K h=rQh\), hence on \(A\)
\[
\mathcal K v\ge|\mathcal Kh|=rQv>rv.
\]
Applying Lemma~2.6(ii) of \cite{DelmasLefkiZitt} with \(S=\mathcal K\), \(v=|h|\), and \(\lambda=r\) gives \(r(\mathcal K_A)>r\) for the restriction \(\mathcal K_A:=1_A\mathcal K1_A\) to \(A\), contradicting the monotonicity bound \(r(\mathcal K_A)\le r(\mathcal K)=r\). Lemma~5.2 of \cite{DelmasDronnierZitt} (Lemma~4.2 of its preprint) is the corresponding integral-operator form of this strict-supersolution criterion. The proof above follows the same compression-and-duality mechanism.

\begin{theorem}[Universal sharp critical threshold]\label{thm:universal}
Assume \(W\in C(K\times K)\), \(W\ge0\), and \(\eta>0\). Put \(r:=r(\mathcal K)\).
\begin{enumerate}[label=(\roman*)]
\item For every \(\lambda\ge0\) and every \(g\in C(K)\), equation \eqref{eq:main} has at least one solution.
\item If \(r=0\), then for every \(\lambda\ge0\) and every \(g\in C(K)\) the solution is unique.
\item If \(r>0\) and \(0\le\lambda r\le1\), then for every \(g\in C(K)\) the solution is unique.
\item If \(r>0\) and \(\lambda r>1\), then the zero-forcing equation has at least three distinct solutions \(0,p_\lambda,-p_\lambda\), with \(p_\lambda\in C(K)\), \(p_\lambda\ge0\), \(p_\lambda\ne0\).
\end{enumerate}
Consequently, when \(r(\mathcal K)>0\), the value \(1/r(\mathcal K)\) is the sharp uniform uniqueness threshold over all forcings for \emph{every} continuous nonnegative kernel; when \(r(\mathcal K)=0\), uniqueness holds for every \(\lambda\ge0\).
\end{theorem}

\begin{proof}
Part (i) is Proposition~\ref{prop:existence}.

For uniqueness, suppose \(p\ne q\) solve \eqref{eq:main} with the same \(g\) and put \(h:=p-q\). Subtracting gives
\[
Qh=\lambda\mathcal K h,\qquad
Q(x):=1+\eta\bigl(p(x)^2+p(x)q(x)+q(x)^2\bigr)\ge1.
\]
Moreover, \(Q(x)>1\) at every point where \(h(x)\ne0\). If \(\lambda=0\), then \(Qh=0\), hence \(h=0\), a contradiction.

Assume \(\lambda>0\) and put \(T:=M_{1/Q}\mathcal K\). Then \(h=\lambda Th\), so \(1/\lambda\) is an eigenvalue of \(T\). If \(\lambda r<1\), the comparison \(0\le T\le\mathcal K\) implies \(r(T)\le r\), whence
\[
\frac1\lambda\le r(T)\le r,
\]
contradicting \(\lambda r<1\). The same argument excludes \(\lambda>0\) when \(r=0\).

If \(\lambda r=1\), then \(Th=rh\), which contradicts Lemma~\ref{lem:compression} because \(Q>1\) on \(\{h\ne0\}\). This proves (ii) and (iii).

For (iv), let \(\lambda r>1\). By Krein--Rutman there exists \(\varphi\in C(K)\), \(\varphi\ge0\), \(\varphi\not\equiv0\), with \(\mathcal K\varphi=r\varphi\). Choose \(\varepsilon>0\) such that
\[
\eta\varepsilon^2\|\varphi\|_\infty^2\le\lambda r-1.
\]
Then
\[
F(\varepsilon\varphi):=A(\varepsilon\varphi)-\lambda\mathcal K(\varepsilon\varphi)
=\varepsilon(1-\lambda r)\varphi+\eta\varepsilon^3\varphi^3\le0.
\]
Choose \(M>0\) large enough that \(M\ge\varepsilon\|\varphi\|_\infty\) and \(1+\eta M^2\ge\lambda\|\mathcal K\|\). For \(v:=M1_K\),
\[
F(v)=M\bigl[(1+\eta M^2)1_K-\lambda\mathcal K1_K\bigr]\ge0.
\]
Thus \(\varepsilon\varphi\) is a subsolution and \(v\) is a supersolution for \(T_\lambda(p):=B(\lambda\mathcal Kp)\). The monotone iteration \(u_0=\varepsilon\varphi\), \(u_{n+1}=T_\lambda(u_n)\), is nondecreasing and bounded above by \(v\). Since \(T_\lambda\) is continuous and compact, the sequence has relatively compact range in \(C(K)\); being monotone and bounded above by \(v\), it converges uniformly to a fixed point \(p_\lambda\) satisfying \(p_\lambda\ge\varepsilon\varphi\not\equiv0\). By oddness of \(A\) and linearity of \(\mathcal K\), \(-p_\lambda\) is also a solution, and \(0,p_\lambda,-p_\lambda\) are distinct.
\end{proof}

\begin{remark}\label{rem:eta}
The assumption \(\eta>0\) is essential at the endpoint. For \(\eta=0\) the equation is linear, and at \(\lambda=1/r(\mathcal K)\) any eigenfunction \(\varphi\) of \(\mathcal K\) gives both \(0\) and \(\varphi\) as solutions for \(g=0\). In contrast, Theorem~\ref{thm:universal} shows that strong positivity is not needed for endpoint uniqueness.
\end{remark}

\section{Strong positivity and the positive branch}\label{sec:positive}

We now impose the strong-positivity condition \eqref{eq:strong}. It is needed for pointwise positivity of solutions and for the one-dimensional positive pitchfork analysis. Typical examples are \(W>0\) pointwise together with full support of \(\mu\), and kernels such as \(W(x,y)=|x-y|^\alpha\) (\(\alpha>0\)) on an interval with Lebesgue measure. Under \eqref{eq:strong}, the measure automatically has full support: indeed, if a nonempty open set \(V\) had \(\mu(V)=0\), one could choose a nonzero continuous \(f\ge0\) supported in \(V\); then \(f=0\) \(\mu\)-a.e.\ and hence \(\mathcal Kf=0\), contradicting \eqref{eq:strong}.

\subsection{Principal spectrum and pitchfork}

\begin{lemma}[Principal spectral data]\label{lem:principal}
Assume \eqref{eq:strong}. Then \(r:=r(\mathcal K)>0\) is an algebraically simple eigenvalue, and there exist \(\varphi\in C(K)\), \(\varphi>0\) pointwise, and \(\psi\in C(K)^*\) with
\[
\mathcal K\varphi=r\varphi,\qquad \psi\mathcal K=r\psi,\qquad \psi(\varphi)=1,
\]
such that \(\psi(f)>0\) for every nonzero \(f\in C(K)\) with \(f\ge0\).
\end{lemma}

\begin{proof}
First, \(\mathcal K1_K>0\) pointwise by \eqref{eq:strong}, so by compactness \(m:=\min_K\mathcal K1_K>0\). Since \(\mathcal K\) is positive, \(\mathcal K^n1_K\ge m^n1_K\) for every \(n\ge1\), whence \(r(\mathcal K)\ge m>0\). Since \(\mathcal K\) is compact and strongly positive, the strong Krein--Rutman theorem \cite{KreinRutman,Schaefer,LemmensNussbaum} then gives \(r>0\) algebraically simple, an eigenfunction \(\varphi\ge0\) nonzero, and a nonzero positive left eigenfunctional \(\psi\). Since \(\varphi=r^{-1}\mathcal K\varphi\), strong positivity yields \(\varphi>0\) pointwise. Also \(\psi(1)>0\): otherwise, writing any \(f\in C(K)\) as the difference of two nonnegative functions bounded by \(\|f\|_\infty 1_K\), we would obtain \(\psi(f)=0\) for all \(f\) and hence \(\psi=0\), a contradiction. If \(f\ge0\) is nonzero, then \(\mathcal Kf>0\) pointwise, hence \(\min_K\mathcal Kf>0\) by compactness, and
\[
r\psi(f)=\psi(\mathcal Kf)\ge (\min_K\mathcal Kf)\psi(1)>0.
\]
Thus \(\psi(f)>0\); in particular \(\psi(\varphi)>0\), and we normalize \(\psi(\varphi)=1\).
\end{proof}

\begin{theorem}[Principal supercritical pitchfork]\label{thm:pitchfork}
Assume \eqref{eq:strong}, and let \(\varphi,\psi,r\) be as in Lemma~\ref{lem:principal}. Put \(\lambda_0:=1/r\). For \(g=0\), the point \((0,\lambda_0)\) is a supercritical pitchfork bifurcation: there is a curve of nontrivial solutions
\[
p_\pm(s)=\pm s\varphi+O(s^3),\qquad
\lambda(s)=\lambda_0+c\,s^2+O(s^4),
\qquad
c:=\frac{\eta\,\psi(\varphi^3)}{r}>0.
\]
In particular, for every sufficiently small \(\lambda>\lambda_0\) there are exactly two nonzero solutions near \(0\), and these are positive and negative respectively. Any nonzero nonnegative solution with \(g=0\) satisfies \(\lambda r>1\).
\end{theorem}

\begin{proof}
Set \(\lambda_0:=1/r\), \(\mathcal L:=I-\lambda_0\mathcal K\), and \(Y:=\ker\psi\). Since \(\mathcal K\) is compact and \(r\) is algebraically simple, \(\mathcal L\) is Fredholm of index zero, \(\ker\mathcal L=\operatorname{span}\{\varphi\}\), and \(\psi\mathcal L=0\). Hence \(\operatorname{Ran}\mathcal L=Y\) and \(\mathcal L|_Y:Y\to Y\) is an isomorphism. Let \(P:=\varphi\otimes\psi\), \(Q:=I-P\).

Write \(\lambda=\lambda_0+\nu\) and \(p=s\varphi+w\), \(w\in Y\). Then
\[
F(p,\lambda):=A(p)-\lambda\mathcal Kp
=\mathcal Lw+\eta(s\varphi+w)^3-\nu\mathcal K(s\varphi+w).
\]
The derivative of the complementary equation \(QF=0\) with respect to \(w\) at \((s,\nu)=(0,0)\) is \(Q\mathcal L|_Y=\mathcal L|_Y\), which is an isomorphism; hence the analytic implicit-function theorem applies and yields a unique real-analytic solution \(w=w(s,\nu)\in Y\) with \(w(0,\nu)=0\). Uniqueness also gives oddness in \(s\). Because \(\mathcal K(Y)\subset Y\) and \(Q\mathcal K\varphi=0\), the order-\(s\) equation is
\[
(\mathcal L|_Y-\nu\mathcal K|_Y)w_1(\nu)=0,
\]
where \(w_1(\nu)\) is the coefficient of \(s\) in \(w(s,\nu)\). Since \(\mathcal L|_Y-\nu\mathcal K|_Y\) is invertible for sufficiently small \(|\nu|\), we obtain \(w_1(\nu)=0\). Hence \(w(s,\nu)=s^3v(\nu)+O(s^5)\).

Reducing with \(\psi\) and using \(\psi\mathcal L=0\), \(\psi(w)=0\), \(\psi\mathcal K=r\psi\), we obtain
\[
0=\psi F
=\eta\psi\bigl((s\varphi+w)^3\bigr)-r\nu s.
\]
Expanding and writing \(\tau=s^2\) gives
\[
0=\eta\tau\psi(\varphi^3)+3\eta\tau^2\psi(\varphi^2v(\nu))-r\nu+O(\tau^3).
\]
Since \(\psi(\varphi^3)>0\), the analytic implicit-function theorem yields a unique analytic curve \(\nu(\tau)=c\tau+O(\tau^2)\) with \(c=\eta\psi(\varphi^3)/r>0\). Setting \(p(s):=s\varphi+w(s,\nu(s^2))\) gives the stated expansion and local classification; here \(p'(0)=\varphi\ne0\), so this parametrizes all solutions in a neighbourhood of \((0,\lambda_0)\). Since \(\varphi>0\) and \(p(s)=s\varphi+O(s^3)\), the branch \(p_+(s)\) with \(s>0\) is positive for small \(s>0\), and \(p_-=-p_+\). The last assertion follows from the uniqueness part of Theorem~\ref{thm:universal}.
\end{proof}

Next we record the global existence and uniqueness of the positive solution above \(\lambda_0\).

\subsection{Global positive branch}

\begin{proposition}[Global positive solution]\label{prop:global-positive}
Assume \eqref{eq:strong}, let \(\lambda_0=1/r\), and let \(\lambda>\lambda_0\). Then the zero-forcing equation has a unique nonzero nonnegative solution \(p_\lambda\in C(K)\), which satisfies \(p_\lambda(x)>0\) for every \(x\in K\), and a unique nonzero nonpositive solution \(-p_\lambda\). In particular, apart from the trivial solution \(0\), it has exactly one strictly positive solution and exactly one strictly negative solution (sign-changing solutions are not considered in this proposition).
\end{proposition}

\begin{proof}
Choose \(\varepsilon>0\) such that \(\eta\varepsilon^2\|\varphi\|_\infty^2\le\lambda r-1\). As in the proof of Theorem~\ref{thm:universal}(iv), the sequence
\[
u_0=\varepsilon\varphi,\qquad u_{n+1}=B(\lambda\mathcal Ku_n),
\]
is nondecreasing and bounded above by a sufficiently large constant supersolution. Compactness of \(B\circ(\lambda\mathcal K)\) gives relative compactness of the monotone sequence; being bounded above by a constant supersolution, it converges uniformly to a solution \(p_\lambda\ge\varepsilon\varphi>0\). Thus \(p_\lambda\) is strictly positive pointwise. Moreover, any nonzero nonnegative solution \(q\) satisfies \(\mathcal Kq>0\) pointwise by \eqref{eq:strong}, hence \(q=A^{-1}(\lambda\mathcal Kq)>0\) pointwise; thus it suffices to consider strictly positive solutions.

For uniqueness, let \(p,q>0\) be two positive solutions and set
\[
t:=\max_{x\in K}\frac{p(x)}{q(x)}.
\]
If \(t>1\), choose \(x_0\) with \(p(x_0)=tq(x_0)\). Since \(\eta>0\),
\[
A(p(x_0))=A(tq(x_0))>tA(q(x_0)).
\]
On the other hand \(p\le tq\) gives
\[
A(p(x_0))=\lambda\mathcal Kp(x_0)\le t\lambda\mathcal Kq(x_0)=tA(q(x_0)),
\]
a contradiction. Hence \(p\le q\); interchanging \(p,q\) yields \(p=q\). The negative solution follows by oddness.
\end{proof}

\begin{theorem}[Global hyperbolicity and monotonicity of the positive branch]\label{thm:global-branch}
Assume \eqref{eq:strong}, and let \(p_\lambda\) be the unique positive solution from Proposition~\ref{prop:global-positive}. Put
\[
Q_\lambda:=1+3\eta p_\lambda^2,\qquad
L_\lambda:=A'(p_\lambda)I-\lambda\mathcal K
=M_{Q_\lambda}-\lambda\mathcal K.
\]
Then:
\begin{enumerate}[label=(\roman*)]
\item \(p_\lambda\to0\) in \(C(K)\) as \(\lambda\downarrow\lambda_0\).
\item \(L_\lambda\) is invertible for every \(\lambda>\lambda_0\), and \(L_\lambda^{-1}\) is a strictly positive operator: it maps every nonzero nonnegative function to a strictly positive function.
\item The map \(\lambda\mapsto p_\lambda\) is real-analytic on \((\lambda_0,\infty)\), is strictly increasing in the pointwise order, and
\[
p_\lambda'=L_\lambda^{-1}\mathcal Kp_\lambda>0
\quad\text{pointwise}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), the bound \eqref{eq:apriori2} shows that \(p_\lambda\) is bounded as \(\lambda\downarrow\lambda_0\). Since \(p_\lambda=B(\lambda\mathcal Kp_\lambda)\), compactness of \(\mathcal K\) implies that \(p_\lambda\) is relatively compact in \(C(K)\). Any cluster point \(p_*\) is nonnegative and solves the zero-forcing equation at \(\lambda_0\), so Theorem~\ref{thm:universal}(iii) gives \(p_*=0\). Thus the whole family converges to \(0\).

For (ii), define
\[
S_\lambda:=M_{1/Q_\lambda}\lambda\mathcal K.
\]
Then \(S_\lambda\) is compact and strongly positive and
\[
S_\lambda p_\lambda
=\frac{\lambda\mathcal Kp_\lambda}{Q_\lambda}
=\frac{A(p_\lambda)}{A'(p_\lambda)}
=\frac{1+\eta p_\lambda^2}{1+3\eta p_\lambda^2}\,p_\lambda.
\]
Since \(p_\lambda>0\) pointwise and continuous on compact \(K\), it has a positive minimum. The function \(s\mapsto(1+\eta s^2)/(1+3\eta s^2)\) is strictly decreasing on \((0,\infty)\), so
\[
0<\theta_\lambda:=
\max_{x\in K}\frac{1+\eta p_\lambda(x)^2}{1+3\eta p_\lambda(x)^2}<1,
\]
and \(S_\lambda p_\lambda\le\theta_\lambda p_\lambda\). With the equivalent weighted norm
\[
\|f\|_{p_\lambda}:=\left\|\frac{f}{p_\lambda}\right\|_\infty,
\]
we get \(\|S_\lambda f\|_{p_\lambda}\le\theta_\lambda\|f\|_{p_\lambda}\). Hence \(r(S_\lambda)\le\theta_\lambda<1\), so \(I-S_\lambda\) is invertible with
\[
(I-S_\lambda)^{-1}=\sum_{n=0}^\infty S_\lambda^n\ge0.
\]
Since \(L_\lambda=M_{Q_\lambda}(I-S_\lambda)\), it follows that
\[
L_\lambda^{-1}=(I-S_\lambda)^{-1}M_{1/Q_\lambda}
\]
is positive. It is strictly positive: for every nonzero \(f\ge0\), the zeroth and first terms of the Neumann series give
\[
L_\lambda^{-1}f\ge M_{1/Q_\lambda}f+S_\lambda M_{1/Q_\lambda}f
\ge \lambda M_{1/Q_\lambda}\mathcal K\bigl(M_{1/Q_\lambda}f\bigr),
\]
and the last function is strictly positive pointwise by strong positivity of \(\mathcal K\) because \(M_{1/Q_\lambda}f\) is nonzero and nonnegative.

For (iii), the equation \(F(p_\lambda,\lambda)=0\) is real-analytic, and \(D_pF(p_\lambda,\lambda)=L_\lambda\) is invertible. The analytic implicit-function theorem gives a local real-analytic branch through each \((\lambda,p_\lambda)\); uniqueness of the positive solution patches these branches into a single real-analytic map on \((\lambda_0,\infty)\). Differentiating \(F(p_\lambda,\lambda)=0\) yields
\[
L_\lambda p_\lambda'=\mathcal Kp_\lambda.
\]
Since \(p_\lambda>0\) is nonzero, strong positivity gives \(\mathcal Kp_\lambda>0\) pointwise. By (ii), \(p_\lambda'=L_\lambda^{-1}\mathcal Kp_\lambda>0\) pointwise. Integrating in \(\lambda\) gives strict monotonicity.
\end{proof}

\subsection{Large-coupling asymptotics}

The large-\(\lambda\) behavior of \(p_\lambda\) is governed by a nonlinear profile.

\begin{lemma}[Nonlinear profile]\label{lem:profile}
Assume \eqref{eq:strong}. There exists a unique \(w\in C(K)\), \(w>0\) pointwise, satisfying
\begin{equation}\label{eq:profile}
\mathcal K w=w^3.
\end{equation}
\end{lemma}

\begin{proof}
For uniqueness, suppose \(w_1,w_2>0\) solve \eqref{eq:profile}, and let \(t:=\max_K w_1/w_2\). If \(t>1\), choose \(x_0\) with \(w_1(x_0)=tw_2(x_0)\). Then
\[
t^3w_2(x_0)^3=w_1(x_0)^3
=(\mathcal Kw_1)(x_0)
\le t(\mathcal Kw_2)(x_0)
=tw_2(x_0)^3,
\]
so \(t^3\le t\), a contradiction. Thus \(w_1\le w_2\), and symmetry gives equality.

For existence, consider \(\Phi(u):=(\mathcal Ku)^{1/3}\). Choose \(\varepsilon>0\) so small that
\(\varepsilon^{2/3}\le r^{1/3}\|\varphi\|_\infty^{-2/3}\), which gives \(\Phi(\varepsilon\varphi)\ge\varepsilon\varphi\) pointwise, and choose \(M>0\) so large that \(M\ge\varepsilon\|\varphi\|_\infty\) and \(M^{2/3}\ge\|\mathcal K1_K\|_\infty^{1/3}\), which gives \(\varepsilon\varphi\le M1_K\) and \(\Phi(M1_K)\le M1_K\). The map \(\Phi\) sends the order interval \([\varepsilon\varphi,M1_K]\) into a relatively compact subset of \(C(K)\) (by compactness of \(\mathcal K\) and continuity of the cube-root map on bounded nonnegative functions). Hence the monotone iteration starting at \(\varepsilon\varphi\) and bounded above by \(M1_K\) converges uniformly to a fixed point \(w\ge\varepsilon\varphi>0\) of \eqref{eq:profile}.
\end{proof}

\begin{theorem}[Large-\(\lambda\) asymptotics and limiting linearization]\label{thm:asymptotics}
Assume \eqref{eq:strong}, let \(w\) be the profile from Lemma~\ref{lem:profile}, and let \(u_\lambda:=p_\lambda/\sqrt{\lambda}\). Then, as \(\lambda\to+\infty\),
\begin{equation}\label{eq:large-limit}
u_\lambda\longrightarrow \frac{w}{\sqrt{\eta}}
\qquad\text{in }C(K).
\end{equation}
Moreover, the operator \(\mathcal K-3M_{w^2}\) is invertible, and there exists a unique \(e\in C(K)\) satisfying
\[
(\mathcal K-3M_{w^2})e=w.
\]
The positive branch has the expansion in \(C(K)\)
\begin{equation}\label{eq:large-expansion}
p_\lambda
=\sqrt{\frac{\lambda}{\eta}}\,w+\frac{1}{\sqrt{\lambda\eta}}\,e
+O(\lambda^{-3/2})\qquad(\lambda\to+\infty),
\end{equation}
and the linearizations satisfy
\begin{equation}\label{eq:large-lin}
\frac1\lambda L_\lambda\longrightarrow 3M_{w^2}-\mathcal K
\quad\text{in }\mathcal L(C(K)),
\qquad
r(S_\lambda)\longrightarrow\frac13.
\end{equation}
\end{theorem}

\begin{proof}
Put \(\varepsilon:=1/\lambda\) and \(u_\lambda:=p_\lambda/\sqrt{\lambda}\). The equation becomes
\[
\mathcal Ku_\lambda-\eta u_\lambda^3-\varepsilon u_\lambda=0.
\]
From \eqref{eq:apriori2}, \(\|u_\lambda\|_\infty\) is bounded. We show \(u_\lambda\) stays away from zero. Choose \(c>0\) such that \(\eta c^2\|\varphi\|_\infty^2\le r/2\). For \(v:=c\sqrt{\lambda}\,\varphi\),
\[
A(v)-\lambda\mathcal Kv
=c\lambda^{3/2}\varphi\left(\eta c^2\varphi^2-r+\frac1\lambda\right)\le0
\]
for large \(\lambda\). Hence \(v\) is a positive subsolution; together with a large constant supersolution, monotone iteration gives \(p_\lambda\ge v\), so \(u_\lambda\ge c\varphi\). Since \(u_\lambda=\Psi_{1/\lambda}(\mathcal Ku_\lambda)\), where \(\Psi_\varepsilon\) is the inverse of \(s\mapsto\eta s^3+\varepsilon s\), and \(\Psi_\varepsilon(y)\) depends continuously on \((y,\varepsilon)\) on bounded sets, the compactness of \(\mathcal K\) implies that \(u_\lambda\) is relatively compact in \(C(K)\). Thus every subsequential limit \(u\) satisfies
\[
\mathcal Ku=\eta u^3,\qquad u\ge c\varphi>0.
\]
Writing \(w_\infty:=\sqrt{\eta}\,u\), we have \(\mathcal K w_\infty=w_\infty^3\), so \(u=w/\sqrt{\eta}\) by Lemma~\ref{lem:profile}. This proves \eqref{eq:large-limit}.

Set \(S_\infty:=M_{1/(3w^2)}\mathcal K\). It is compact and strongly positive, and
\[
S_\infty w=\frac{\mathcal Kw}{3w^2}=\frac w3.
\]
By strong Krein--Rutman, \(r(S_\infty)=1/3\). Hence \(I-S_\infty\) is invertible, and
\[
\mathcal K-3M_{w^2}=-3M_{w^2}(I-S_\infty)
\]
is invertible.

To obtain the expansion, write the equation for \(u_\lambda\) as
\[
E(u,\varepsilon):=\mathcal Ku-\eta u^3-\varepsilon u=0.
\]
At \((u,\varepsilon)=(w/\sqrt{\eta},0)\),
\[
D_uE=\mathcal K-3M_{w^2},
\]
which is invertible. The analytic implicit-function theorem gives
\[
u(\varepsilon)=\frac{w}{\sqrt{\eta}}+\varepsilon d+O(\varepsilon^2),
\qquad
(\mathcal K-3M_{w^2})d=\frac{w}{\sqrt{\eta}}.
\]
Setting \(e:=\sqrt{\eta}\,d\) yields \((\mathcal K-3M_{w^2})e=w\), and
\[
p_\lambda=\sqrt{\lambda}\,u(1/\lambda)
=\sqrt{\frac{\lambda}{\eta}}\,w+\frac{1}{\sqrt{\lambda\eta}}\,e
+O(\lambda^{-3/2}).
\]
Finally, since \(\lambda/Q_\lambda\to1/(3w^2)\) uniformly, we have \(S_\lambda\to S_\infty\) in \(\mathcal L(C(K))\). Since \(S_\infty\) is compact and \(1/3\) is an isolated eigenvalue of finite multiplicity, for every sufficiently small \(\rho\in(0,1/3)\) the circle \(\gamma_\rho:=\{z\in\mathbb C:|z-1/3|=\rho\}\) does not meet the spectrum of \(S_\infty\). For \(\lambda\) large, \(z-S_\lambda\) is invertible for all \(z\in\gamma_\rho\) (uniformly in \(z\), since \(\|(z-S_\infty)^{-1}\|\) is bounded on \(\gamma_\rho\) and \(S_\lambda\to S_\infty\) in norm), and the associated Riesz projections
\[
P_\lambda:=\frac{1}{2\pi i}\int_{\gamma_\rho}(z-S_\lambda)^{-1}\,\dd z
\]
converge in norm to the corresponding projection for \(S_\infty\); in particular, the spectrum of \(S_\lambda\) is nonempty inside \(\gamma_\rho\). Hence, for large \(\lambda\) there is a spectral point of \(S_\lambda\) within distance \(\rho\) of \(1/3\), so
\[
\liminf_{\lambda\to\infty}r(S_\lambda)\ge\frac13-\rho.
\]
Letting \(\rho\downarrow0\) gives \(\liminf_{\lambda\to\infty}r(S_\lambda)\ge1/3\). Conversely, by the standard upper semicontinuity of the spectral radius under norm convergence (if \(A_n\to A\) in operator norm, then \(\limsup_{n\to\infty}r(A_n)\le r(A)\)), the convergence \(S_\lambda\to S_\infty\) in \(\mathcal L(C(K))\) gives
\[
\limsup_{\lambda\to\infty}r(S_\lambda)\le r(S_\infty)=\frac13.
\]
Combining the two inequalities yields \(r(S_\lambda)\to r(S_\infty)=1/3\), and hence \eqref{eq:large-lin} follows.
\end{proof}

\subsection{Critical blow-up}

\begin{corollary}[Sharp critical blow-up of the inverse linearization]\label{cor:critical-rate}
Assume \eqref{eq:strong}, let \(\lambda_0=1/r\) and \(\delta:=\lambda-\lambda_0>0\). Let \(P:=\varphi\otimes\psi\). Then
\begin{equation}\label{eq:inv-blowup}
L_\lambda^{-1}
=\frac{1}{2r\delta}\,P+O(1)
\quad\text{in }\mathcal L(C(K)),
\end{equation}
and consequently
\[
p_\lambda=\sqrt{\frac{\delta}{c}}\,\varphi+O(\delta^{3/2}),
\qquad
p_\lambda'=\frac{1}{2\sqrt{c\delta}}\,\varphi+O(\sqrt{\delta}),
\]
where \(c=\eta\psi(\varphi^3)/r\).
\end{corollary}

\begin{proof}
Put \(L_0:=I-\lambda_0\mathcal K\), \(Y:=\ker\psi\), and \(Q:=I-P\). Then \(L_0|_Y:Y\to Y\) is an isomorphism and \(L_0\varphi=0\). From the pitchfork expansion, \(\|p_\lambda\|_\infty=O(\sqrt{\delta})\), so
\[
L_\lambda-L_0=3\eta M_{p_\lambda^2}-\delta\mathcal K=O(\delta).
\]
In the block decomposition \(C(K)=\R\varphi\oplus Y\), write \(L_\lambda\) as
\[
L_\lambda=
\begin{pmatrix}
a(\delta)&b(\delta)\\
c(\delta)&D(\delta)
\end{pmatrix}.
\]
Then \(b(\delta),c(\delta)=O(\delta)\) and \(D(\delta)=L_0|_Y+O(\delta)\) is invertible with \(D(\delta)^{-1}=O(1)\). Moreover,
\[
a(\delta)=\psi(L_\lambda\varphi)
=3\eta\psi(p_\lambda^2\varphi)-r\delta.
\]
By the analytic pitchfork expansion of Theorem~\ref{thm:pitchfork},
\[
p_\lambda=s\varphi+O(s^3),\qquad \delta=c\,s^2+O(s^4)
\]
for the corresponding small \(s>0\). Hence \(s^2=\delta/c+O(\delta^2)\) and
\[
p_\lambda^2=\frac{\delta}{c}\varphi^2+O(\delta^2).
\]
Since \(c=\eta\psi(\varphi^3)/r\), we obtain
\[
3\eta\psi(p_\lambda^2\varphi)=3r\delta+O(\delta^2),
\]
hence \(a(\delta)=2r\delta+O(\delta^2)\). The Schur complement is therefore \(2r\delta+O(\delta^2)\), while \(b(\delta)D(\delta)^{-1}c(\delta)=O(\delta^2)\). The block inverse formula gives the top-left entry \(1/(2r\delta)+O(1)\), bounded off-diagonal entries of order \(O(1)\), and a bounded bottom-right block, so \eqref{eq:inv-blowup} follows. The expansions for \(p_\lambda\) and \(p_\lambda'\) follow from the pitchfork expansion and \(p_\lambda'=L_\lambda^{-1}\mathcal Kp_\lambda\).
\end{proof}

\section{Secondary bifurcations}\label{sec:secondary}

We now consider algebraically simple positive eigenvalues of \(\mathcal K\) other than the principal one.

\subsection{Secondary bifurcation expansion}

\begin{theorem}[Secondary bifurcations and degenerate expansion]\label{thm:secondary}
Assume \eqref{eq:strong}. Let \(\sigma>0\), \(\sigma\ne r(\mathcal K)\), be an algebraically simple real eigenvalue of \(\mathcal K\), and let \(\varphi\in C(K)\), \(\psi\in C(K)^*\) satisfy
\[
\mathcal K\varphi=\sigma\varphi,\qquad
\psi\mathcal K=\sigma\psi,\qquad
\psi(\varphi)=1.
\]
The normalization \(\psi(\varphi)=1\) is legitimate: algebraic simplicity of \(\sigma\) implies that \(I-\sigma^{-1}\mathcal K\) is Fredholm of index zero with \(\operatorname{Ran}(I-\sigma^{-1}\mathcal K)=\ker\psi\); if \(\psi(\varphi)=0\), then \(\varphi\in\operatorname{Ran}(I-\sigma^{-1}\mathcal K)\), which would yield a vector in \(\ker(I-\sigma^{-1}\mathcal K)^2\setminus\ker(I-\sigma^{-1}\mathcal K)\), contradicting algebraic simplicity. Here \(\psi\) is not assumed to be positive. Put \(\lambda_*:=1/\sigma\), \(Y:=\ker\psi\), \(P:=\varphi\otimes\psi\), \(Q:=I-P\), and let
\[
\mathcal L:=I-\frac1\sigma\mathcal K,\qquad
\mathcal R:=(\mathcal L|_Y)^{-1}:Y\to Y.
\]
Then \(\lambda_*>\lambda_0\), \(\varphi\) changes sign, and there exist real-analytic functions \(s\mapsto p(s)\in C(K)\) and \(s\mapsto\lambda(s)\in\R\) on a small interval \((-\delta,\delta)\) such that
\[
A(p(s))=\lambda(s)\mathcal Kp(s),\qquad
p(0)=0,\qquad \lambda(0)=\lambda_*,
\]
\[
p(-s)=-p(s),\qquad \lambda(-s)=\lambda(s),
\]
and
\begin{equation}\label{eq:secondary-expansion}
p(s)=s\varphi+O(s^3),\qquad
\lambda(s)=\lambda_*+c\,s^2+d\,s^4+O(s^6),
\end{equation}
where
\begin{equation}\label{eq:secondary-c}
c=\frac{\eta\,\psi(\varphi^3)}{\sigma},
\end{equation}
and, with \(v_0:=-\eta\,\mathcal R Q(\varphi^3)\),
\begin{equation}\label{eq:secondary-d}
d=\frac{3\eta}{\sigma}\,\psi(\varphi^2 v_0)
=-\frac{3\eta^2}{\sigma}\,
\psi\!\left(\varphi^2\,\mathcal R Q(\varphi^3)\right).
\end{equation}
In a sufficiently small neighbourhood of \((0,\lambda_*)\), the trivial solutions \((0,\lambda)\) and the two opposite nontrivial half-branches \(p(s)\) and \(-p(s)=p(-s)\) (for \(s>0\)) are the only solutions. If \(c\ne0\), the bifurcation is a nondegenerate supercritical pitchfork when \(c>0\) and a nondegenerate subcritical pitchfork when \(c<0\). If \(c=0\), then \(\psi(\varphi^3)=0\) and \(Q(\varphi^3)=\varphi^3\). Writing
\[
d=-\frac{3\eta^2}{\sigma}\psi\!\left(\varphi^2\mathcal R(\varphi^3)\right),
\]
we have that when \(d\ne0\) the branch is supercritical if \(d>0\) and subcritical if \(d<0\). If \(c=d=0\), write the analytic expansion
\[
\lambda(s)-\lambda_*=\sum_{k\ge3}a_k s^{2k};
\]
the first nonzero coefficient \(a_k\) determines the side (supercritical if \(a_k>0\), subcritical if \(a_k<0\)), and if all coefficients vanish, the branch lies in the line \(\lambda=\lambda_*\).
\end{theorem}

\begin{proof}
Since \(r\) is the spectral radius of \(\mathcal K\) and \(\sigma\ne r\) is a positive eigenvalue, \(0<\sigma<r\), hence \(\lambda_*=1/\sigma>1/r=\lambda_0\). If \(\varphi\) did not change sign, then after replacing it by \(-\varphi\) we could assume \(\varphi\ge0\), \(\varphi\not\equiv0\). Strong positivity gives \(\mathcal K\varphi>0\) pointwise, so \(\varphi=\sigma^{-1}\mathcal K\varphi>0\). But a positive eigenfunction of a strongly positive compact operator must correspond to the spectral radius \(r\): indeed, if \(\psi_r\) is the positive left eigenfunctional for \(r\) from Lemma~\ref{lem:principal}, then \(\psi_r(\varphi)>0\) and \(r\psi_r(\varphi)=\psi_r(\mathcal K\varphi)=\sigma\psi_r(\varphi)\), forcing \(\sigma=r\). This contradiction shows that \(\varphi\) changes sign.

Since \(\sigma\) is algebraically simple, \(\ker\mathcal L=\operatorname{span}\{\varphi\}\), \(\operatorname{Ran}\mathcal L=\ker\psi=Y\), and \(\mathcal L|_Y:Y\to Y\) is an isomorphism. Also \(\mathcal K(Y)\subset Y\) and \(Q\mathcal K\varphi=0\).

Write \(\lambda=\lambda_*+\nu\), \(p=s\varphi+w\) with \(w\in Y\), and set \(F(p,\lambda):=A(p)-\lambda\mathcal Kp\). Then
\[
F(p,\lambda_*+\nu)=\mathcal Lw+\eta(s\varphi+w)^3-\nu\mathcal K(s\varphi+w).
\]
The derivative of the complementary equation \(QF=0\) with respect to \(w\) at \((s,\nu)=(0,0)\) is \(Q\mathcal L|_Y=\mathcal L|_Y\), which is an isomorphism; hence the analytic implicit-function theorem yields a unique real-analytic solution \(w=w(s,\nu)\in Y\) with \(w(0,\nu)=0\), and uniqueness gives oddness in \(s\). Since \(\mathcal K(Y)\subset Y\) and \(Q\mathcal K\varphi=0\), the order-\(s\) equation implies \(w_1(\nu)=0\). Hence
\[
w(s,\nu)=s^3v(\nu)+O(s^5),\qquad
v(0)=-\eta\mathcal RQ(\varphi^3)=v_0.
\]
Reducing with \(\psi\) gives
\[
0=\psi F=\eta\psi\bigl((s\varphi+w)^3\bigr)-\sigma\nu s.
\]
Writing \(\tau=s^2\) and expanding,
\[
0=\eta\tau\psi(\varphi^3)+3\eta\tau^2\psi(\varphi^2v(\nu))
-\sigma\nu+O(\tau^3).
\]
The analytic implicit-function theorem yields a unique analytic \(\nu(\tau)=c\tau+d\tau^2+O(\tau^3)\). The \(\tau\)-coefficient gives \eqref{eq:secondary-c}, and the \(\tau^2\)-coefficient gives \(d=3\eta\psi(\varphi^2v_0)/\sigma\), which is \eqref{eq:secondary-d}. Equivalently, after dividing by \(s\), the reduced equation has the form \(H(\tau,\nu)=0\) with \(H(0,0)=0\) and \(H_\nu(0,0)=-\sigma\ne0\); thus its zero set near \((0,0)\) is exactly the graph \(\nu=\nu(\tau)\). Together with the complementary equation, this shows that in a sufficiently small neighborhood of \((0,\lambda_*)\) every solution is either trivial (\(s=0\)) or belongs to this branch. Setting \(p(s):=s\varphi+w(s,\nu(s^2))\) gives the stated branch and local classification. If \(c=0\), then \(\psi(\varphi^3)=0\), hence \(\varphi^3\in Y\) and \(Q(\varphi^3)=\varphi^3\); substituting into \eqref{eq:secondary-d} gives the quartic criterion. The final assertions about the case \(c=d=0\) follow from the analyticity of \(\nu(\tau)\).
\end{proof}

\subsection{Symmetric kernels}

\begin{corollary}[Symmetric kernels]\label{cor:symmetric}
In the setting of Theorem~\ref{thm:secondary}, suppose that \(W\) is symmetric. Then
\[
\psi(f)=\frac{\int_K\varphi f\,\dd\mu}{\int_K\varphi^2\,\dd\mu},
\]
and
\[
c=\frac{\eta\int_K\varphi^4\,\dd\mu}
        {\sigma\int_K\varphi^2\,\dd\mu}>0.
\]
Thus every algebraically simple positive secondary eigenvalue of a symmetric strongly positive kernel produces a nondegenerate supercritical branch of sign-changing solutions, and the degenerate case \(c=0\) cannot occur.
\end{corollary}

\begin{proof}
Symmetry makes \(\mathcal K\) self-adjoint on \(L^2(K,\mu)\), and the displayed formula is the corresponding left eigenfunctional. Then \(\psi(\varphi^3)=\int\varphi^4/\int\varphi^2>0\), so \(c>0\).
\end{proof}

\subsection{Examples}

\begin{example}[A degenerate non-symmetric secondary bifurcation]\label{ex:degenerate}
Let \(K=\{1,2,3\}\) with counting measure, \(\eta=1\), and
\[
W=\begin{pmatrix}
41&25&39\\
29&109&3\\
46&110&66
\end{pmatrix}.
\]
All entries are positive, so \(W\) defines a strongly positive operator. Direct multiplication gives
\[
W\begin{pmatrix}1\\1\\2\end{pmatrix}
=144\begin{pmatrix}1\\1\\2\end{pmatrix},\qquad
W\begin{pmatrix}2\\-1\\1\end{pmatrix}
=48\begin{pmatrix}2\\-1\\1\end{pmatrix},\qquad
W\begin{pmatrix}9\\-3\\-2\end{pmatrix}
=24\begin{pmatrix}9\\-3\\-2\end{pmatrix}.
\]
Thus \(r(W)=144\), and the three eigenvalues \(144,48,24\) are algebraically simple and positive; in particular, \(\sigma=48\) is an algebraically simple positive secondary eigenvalue with right eigenfunction \(\varphi=(2,-1,1)^T\). A left eigenvector, viewed as a row vector, i.e., the linear functional \(x\mapsto\psi_0\cdot x\), is \(\psi_0=(1,5,-3)\), which satisfies \(\psi_0\cdot\varphi=-6\); the normalization \(\psi(\varphi)=1\) therefore gives \(\psi=(-1/6,-5/6,1/2)\). Moreover,
\[
\psi(\varphi^3)=\frac{-1}{6}\cdot 8-\frac{5}{6}\cdot(-1)+\frac12\cdot 1=0,
\]
so \(c=0\). Solving
\[
\Bigl(I-\frac1{48}W\Bigr)g=\varphi^3,\qquad \psi(g)=0,
\]
gives \(g=(103/8,-41/8,-17/4)^T\). Hence
\[
d=-\frac{3}{48}\,\psi(\varphi^2 g)=\frac{103}{256}>0.
\]
By Theorem~\ref{thm:secondary}, this is a genuinely quartic, supercritical degenerate secondary bifurcation. In particular, the degenerate case \(c=0\) is non-vacuous even for a strictly positive finite-dimensional integral operator (a matrix kernel).
\end{example}

\begin{example}[Two-point symmetric kernel]\label{ex:secondary}
Let \(K=\{1,2\}\) with counting measure, \(\eta=1\), and
\[
W=\begin{pmatrix}2&1\\1&2\end{pmatrix}.
\]
Then \(W>0\), \(r=3\) with eigenfunction \((1,1)\), and \(\sigma=1\) is an algebraically simple positive secondary eigenvalue with eigenfunction \((1,-1)\). Thus \(\lambda_0=1/3\) and \(\lambda_*=1\). For every \(\lambda>1\), the secondary branch is
\[
p_\pm(\lambda)=\pm\bigl(\sqrt{\lambda-1},-\sqrt{\lambda-1}\bigr).
\]
At \(\lambda=2\), direct calculation gives exactly five solutions:
\[
(0,0),\qquad \pm(\sqrt5,\sqrt5),\qquad \pm(1,-1).
\]
The last pair comes from the secondary branch; hence the total number of solutions of a strictly positive symmetric kernel need not remain three beyond the principal pitchfork.
\end{example}

\section{Concluding remarks}\label{sec:conclusion}

We have proved that, when \(r(\mathcal K)>0\), the reciprocal spectral radius \(1/r(\mathcal K)\) is the sharp uniform uniqueness threshold for every continuous nonnegative kernel, including at the critical endpoint \(\lambda r(\mathcal K)=1\), without any positivity-improving assumption; when \(r(\mathcal K)=0\), uniqueness holds for every \(\lambda\ge0\). Under the additional strong-positivity condition, the positive branch is globally analytic, strictly increasing, hyperbolic, and has explicit nonlinear large-coupling asymptotics. At algebraically simple positive secondary eigenvalues, the local bifurcation is governed by two explicitly computable coefficients; in the degenerate case the coefficient \(d\) involves only \(\varphi\), \(\psi\), and the inverse of \(I-\sigma^{-1}\mathcal K\) restricted to \(\ker\psi\). Natural open questions concern the exact total number of sign-changing solutions for general non-symmetric strongly positive kernels and the extension of the compression argument to noncompact or degenerate kernels.

\end{document}